\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples and a sharp bound for proportional hypergraph burning}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\FF}{\mathbb F}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\title{Counterexamples and a sharp bound for proportional hypergraph burning}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{05C65, 05C57, 05B07, 05B05}
\keywords{hypergraph burning, lazy burning number, proportion, Steiner triple system, block design, automorphism group}

\begin{document}

\begin{abstract}
In proportional hypergraph burning with a proportion $p$, all vertices of an edge $e$ catch fire as soon as at least
$\lceil p|e|\rceil$ of them burn. The lazy burning number is the least number of vertices that have to be set on fire at
the start so that everything burns in the end. Burgess, Hawkin, Howse, Jones and Pike conjectured that it is at
most $\lceil pn\rceil$ for every connected hypergraph with $n$ vertices in which every edge can spread the fire. We
determine the largest lazy burning number for all $p$ and $n$. The conjectured bound holds for all such hypergraphs if and
only if $p=1/m$ for an integer $m$, the case that they proved, and the smallest counterexample has five
vertices. Two more conjectures of the same paper were refuted first by Zixuan He, in December 2026. We give smaller examples:
a hypergraph with four vertices and two edges for which two proportions have equal lazy burning numbers but different burning
numbers, and two Steiner triple systems with $31$ points of which the one with more automorphisms has the smaller lazy
burning number. Here $31$ is the least possible order. With two blocks through any two points, there are examples with $25$
and $13$ points. A Steiner system with $v$ points and lazy burning number $b$ has at most $v^b$ automorphisms.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The process}

A \emph{hypergraph} $H$ consists of a finite nonempty set $V(H)$ of vertices and a finite list of edges, which are sets of
at least two vertices. (Edges with one vertex would have no effect in what follows.) It is \emph{connected} if for every
partition of $V(H)$ into two nonempty parts there is an edge that meets both parts.

Let $0<p<1$. Burgess, Hawkin, Howse, Jones and Pike \cite{BHHJP} introduced the following process. A vertex that is on fire
stays on fire. If at least $\ceil{p|e|}$ vertices of an edge $e$ are on fire, then in the next round all vertices of $e$ are
on fire. There are two numbers that measure how easily the fire spreads.
\begin{itemize}
\item The \emph{lazy burning number} $b_{L,p}(H)$ is the least size of a set $S$ of vertices with the following property. If
the vertices in $S$ are set on fire at the start, then in the end all vertices are on fire.
\item The \emph{burning number} $b_p(H)$ belongs to a game with rounds. At the start nothing is on fire. In every round we
choose a vertex that was not on fire at the end of the round before, and set it on fire. At the same time the fire spreads
once, from the vertices that were on fire at the end of the round before. Then $b_p(H)$ is the least number of rounds after
which all vertices can be on fire.
\end{itemize}
An edge $e$ with $\ceil{p|e|}=|e|$ never sets fire to a vertex. Such an edge is called \emph{non-flammable}.

For an example let $H$ be the hypergraph on the left of Figure~\ref{fig:small}. It has the vertices $a,b,c,d,e$ and the edges
$\{a,b,c\}$ and $\{c,d,e\}$. Let $p=2/5$. Then an edge needs $\ceil{6/5}=2$ burning vertices. If we set $a$ and $b$ on fire,
then $c$ is on fire in the next round. Now the other edge has only one burning vertex, and the fire stops. In the same way
any two vertices of an edge burn only this edge, and two vertices that have no common edge burn nothing else. So two
vertices are not enough. Three vertices are enough, for example $a$, $b$ and $d$, and hence $b_{L,p}(H)=3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[v/.style={circle,fill=black,inner sep=1.5pt}]
  \draw (1,-0.1) ellipse (1.5 and 0.6);
  \draw (3,-0.1) ellipse (1.5 and 0.6);
  \foreach \x/\name in {0/a,1/b,2/c,3/d,4/e} {
    \node[v] at (\x,0) {};
    \node at (\x,-0.32) {\small $\name$};
  }
  \begin{scope}[shift={(7,0)}]
    \draw (0.5,-0.1) ellipse (0.95 and 0.5);
    \draw (1.5,-0.1) ellipse (2.4 and 0.85);
    \foreach \x/\name in {0/1,1/2,2/3,3/4} {
      \node[v] at (\x,0) {};
      \node at (\x,-0.32) {\small $\name$};
    }
  \end{scope}
\end{tikzpicture}
\caption{The smallest counterexamples to Conjectures 2.23 and 2.24 (left, for $p=2/5$) and to Conjecture 3.13 (right, for
the proportions $1/4$ and $1/2$).}
\label{fig:small}
\end{figure}

\subsection{The four conjectures}

Table~\ref{tab:conjectures} contains the four conjectures of \cite{BHHJP} in our words, with the numbers that they have
there. The last one is about the original rule of hypergraph burning \cite{BJP}: a vertex catches fire if it lies in an edge
in which all other vertices are on fire. The lazy burning number for this rule is $b_L(H)$. If all edges have $k$ vertices,
then this is the rule from above with $p=(k-1)/k$. A \emph{BIBD}$(v,k,\lambda)$ consists of $v$ points and a list of blocks
with $k$ points each, where $v>k\ge2$, such that any two points lie together in exactly $\lambda$ blocks. The same block can
occur more than once. We regard the blocks as the edges of a hypergraph.

\begin{table}[ht]
\centering
\caption{The conjectures of Burgess, Hawkin, Howse, Jones and Pike and the answers.}
\label{tab:conjectures}
\begin{tabular}{@{}lp{3.35in}p{2.3in}@{}}
\toprule
No. & conjecture & answer\\
\midrule
2.24 & If a connected hypergraph $H$ has no edge that is non-flammable for the proportion $p\in(0,1)$, then
$b_{L,p}(H)\le\lceil p|V(H)|\rceil$. & False for every $p$ that is not of the form $1/m$ with an integer $m$
(Corollary~\ref{cor:which}).\\[3pt]
2.23 & The same for rational $p$. & The same.\\[3pt]
3.13 & If two proportions $p,q\in(0,1)$ satisfy $b_{L,p}(H)=b_{L,q}(H)$ for a hypergraph $H$, then $b_p(H)=b_q(H)$. & False, see
\cite{HeA}. Four vertices and two edges are enough (Theorem~\ref{thm:rounds}).\\[3pt]
5.1 & Let $H$ and $G$ be BIBDs with the same parameters. If $H$ has more automorphisms than $G$, then
$b_L(H)\ge b_L(G)$. & False, see \cite{HeB}. Two Steiner triple systems with $31$ points are enough
(Theorem~\ref{thm:designs}).\\
\bottomrule
\end{tabular}
\end{table}

The following was known. For $p=1/m$ with an integer $m\ge2$ the bound in the first two conjectures is
\cite[Theorem 2.22]{BHHJP}. It follows that $b_{L,p}(H)\le\ceil{|V(H)|/m}$ if $p\le1/2$ and $m$ is the largest integer with
$p\le1/m$ \cite[Corollary 2.25]{BHHJP}. The authors noticed that the step of their induction can fail for other values
of $p$. One of their examples for this is $p=2/5$ and an edge with three vertices of which two lie in no other edge. Both
edges on the left of Figure~\ref{fig:small} are of this kind. Conjecture 3.13 is true if all edges have the same size
\cite[Corollary 3.15]{BHHJP}. Conjecture 5.1 rests on computations for BIBDs with at most $25$ points
\cite[Table 2]{BHHJP}. A \emph{Steiner triple system} is a BIBD$(v,3,1)$. For these systems $b_L(H)-1$ is the dimension of
$H$ \cite[Theorem 3.5]{BDJMP}, and much is known about it.

The last two conjectures were refuted first by Zixuan He, in two preprints of 21 December 2026. We found our examples
independently and learned of the preprints afterwards. For Conjecture 3.13 there are two families of hypergraphs in
\cite{HeA}. In the first one, any two edges have at most one common vertex and no edge contains another one. For $p=1/3$ and
$p=1/2$ the lazy burning number is $1$, but the difference of the two burning numbers is not bounded. The second family
consists of paths with one more edge that contains all vertices. We use it, too, in the proof of Theorem~\ref{thm:rounds}. For
Conjecture 5.1 there are pairs of BIBD$(v,3,3)$ without repeated blocks in \cite{HeB}. The smallest pair has $49$ points, at
least $2058$ and exactly $336$ automorphisms, and the lazy burning numbers $2$ and $3$. New in the present paper are the answers
to the first two conjectures, the example with four vertices, the examples with $\lambda=1$ and $\lambda=2$, and
Proposition~\ref{prop:true}.

\subsection{Results}

For $1/2\le p<1$ let $r=\ceil{2/(1-p)}-1$. This is the largest integer $r$ with $(1-p)r<2$, and $r\ge3$.

\begin{theorem}\label{thm:bound}
Let $0<p<1$ and $n\ge2$, and suppose that there is a connected hypergraph with $n$ vertices and without non-flammable edges.
Then the largest value of $b_{L,p}(H)$ for such hypergraphs $H$ is
\[
  \Bigl\lceil\frac nm\Bigr\rceil\ \text{ with } m=\Bigl\lfloor\frac1p\Bigr\rfloor\ \text{ if } p\le\frac12,
  \qquad\text{and}\qquad
  n-\Bigl\lceil\frac{n-1}{r-1}\Bigr\rceil\ \text{ if } p\ge\frac12 .
\]
Such hypergraphs exist for all $n$ if $p\le1/2$, and exactly for $n\ge1/(1-p)$ if $p>1/2$.
\end{theorem}

For $p=1/2$ both formulas give $\ceil{n/2}$. For $p\le1/2$ the upper bound is Corollary 2.25 of \cite{BHHJP}, quoted above.
What is new in this case is that it cannot be improved for any $p$ and $n$. The second formula has a counterpart for the original
rule. There $|V(H)|-|E(H)|\le b_L(H)$ holds for every hypergraph without repeated edges
\cite[Corollary 2.2]{BJP}. Among the connected hypergraphs with $n\ge k$ vertices whose edges all have $k$ vertices, the largest value of
$b_L$ is $n-\ceil{(n-1)/(k-1)}$, as shown in public notes of December 2026 \cite[Section 2]{FZ}.

\begin{corollary}\label{cor:which}
The inequality $b_{L,p}(H)\le\ceil{p|V(H)|}$ holds for all connected hypergraphs $H$ without non-flammable edges if and only if
$p=1/m$ for an integer $m\ge2$. The smallest counterexamples have five vertices, and with five vertices they exist exactly for
$1/3<p\le2/5$.
\end{corollary}

Table~\ref{tab:values} shows what the theorem says for some values of $p$. In \cite[Section 5]{BHHJP} it is asked whether the
assumption about non-flammable edges is needed. For $p>1/2$ it is needed for any bound that is better than $n$. If all edges
have two vertices, then they are non-flammable for $p>1/2$, and $b_{L,p}(H)=|V(H)|$.

\begin{table}[ht]
\centering
\caption{The largest lazy burning number for some values of $p$, the smallest number $n$ of vertices of a counterexample to Conjecture
2.24, and the two sides of the conjecture for this $n$.}
\label{tab:values}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$p$ & $3/10$ & $2/5$ & $4/7$ & $3/5$ & $2/3$ & $3/4$ & $4/5$\\
\midrule
largest $b_{L,p}(H)$ & $\ceil{\frac n3}$ & $\ceil{\frac n2}$ & $n-\ceil{\frac{n-1}3}$ & $n-\ceil{\frac{n-1}3}$ &
$n-\ceil{\frac{n-1}4}$ & $n-\ceil{\frac{n-1}6}$ & $n-\ceil{\frac{n-1}8}$\\[4pt]
smallest $n$ & $10$ & $5$ & $7$ & $10$ & $9$ & $12$ & $15$\\
largest $b_{L,p}(H)$ for this $n$ & $4$ & $3$ & $5$ & $7$ & $7$ & $10$ & $13$\\
$\ceil{pn}$ for this $n$ & $3$ & $2$ & $4$ & $6$ & $6$ & $9$ & $12$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:rounds}
Let $H$ be the hypergraph with the vertices $1,2,3,4$ and the edges $\{1,2\}$ and $\{1,2,3,4\}$. Then
$b_{L,1/4}(H)=b_{L,1/2}(H)=1$, but $b_{1/4}(H)=2$ and $b_{1/2}(H)=3$. No hypergraph with fewer vertices is a counterexample to
Conjecture 3.13. For every number $N$ there are a hypergraph $H$ and proportions $p<q$ with $b_{L,p}(H)=b_{L,q}(H)=1$ and
$b_q(H)-b_p(H)>N$.
\end{theorem}

That Conjecture 3.13 is false, and the last statement of the theorem, were proved first by Zixuan He \cite{HeA}. The next theorem
is our answer to Conjecture 5.1, which was refuted first in \cite{HeB}.

\begin{theorem}\label{thm:designs}
There are two Steiner triple systems $H$ and $G$ with $31$ points such that $H$ has at least $465$ automorphisms and
$b_L(H)=3$, while $G$ has at most $256$ automorphisms and $b_L(G)\ge4$. For Steiner triple systems with fewer than $31$ points
Conjecture 5.1 is true.
\end{theorem}

Section~\ref{sec:lambda} contains smaller examples with $\lambda=2$. On the other hand, a large automorphism group does force
a large lazy burning number if $\lambda=1$, in the sense of Proposition~\ref{prop:true}. This may be the reason for the
correlation that was observed in \cite{BHHJP}.

\section{The largest lazy burning number}

In this section $p$ is fixed. For an integer $s\ge2$ let
\[
  g(s)=s-\ceil{ps}=\floor{(1-p)s}.
\]
An edge with $s$ vertices is non-flammable if and only if $g(s)=0$. An edge spreads the fire at most once, and then at least
$\ceil{ps}$ of its vertices are burning already. So it sets fire to at most $g(s)$ vertices. If all vertices of $H$ burn in
the end after a set $S$ was set on fire, then every vertex outside $S$ was set on fire by an edge, and we get
\begin{equation}\label{eq:lower}
  b_{L,p}(H)\ge|V(H)|-\sum_e g(|e|),
\end{equation}
where the sum runs over all edges of $H$.

\begin{lemma}\label{lem:greedy}
Let $0<\mu\le1$ be a number such that $g(s)\ge\mu(s-1)$ for all integers $s\ge2$ with $g(s)\ge1$. Then
$b_{L,p}(H)\le n-\mu(n-1)$ for every connected hypergraph $H$ with $n$ vertices and without non-flammable edges.
\end{lemma}

\begin{proof}
For $n=1$ there is nothing to show. Let $n\ge2$. We choose edges $e_1,\dots,e_k$ as follows. Let $e_1$ be any edge. If the
union $U_i=e_1\cup\dots\cup e_i$ is not yet $V(H)$, then there is an edge $e_{i+1}$ that contains vertices of $U_i$ and other
vertices, because $H$ is connected. We stop when $U_k=V(H)$. Let $s_i=|e_i|$, and for $i\ge2$ let $n_i$ be the number of
vertices of $e_i$ outside $U_{i-1}$. Then $1\le n_i\le s_i-1$ and $s_1+n_2+\dots+n_k=n$.

Let $S$ consist of all but $g(s_1)$ vertices of $e_1$ and, for every $i\ge2$, of all but $\min(n_i,g(s_i))$ of the $n_i$ new
vertices of $e_i$. If $S$ is set on fire, then all vertices of $e_1$ burn, then all vertices of $e_2$, and so on: when
$U_{i-1}$ burns, at most $g(s_i)$ vertices of $e_i$ do not burn, so at least $\ceil{ps_i}$ of them burn. Hence
\[
  b_{L,p}(H)\le|S|=n-g(s_1)-\sum_{i=2}^k\min(n_i,g(s_i)).
\]
By assumption $g(s_1)\ge\mu(s_1-1)$, and for $i\ge2$ we have $g(s_i)\ge\mu(s_i-1)\ge\mu n_i$ and $n_i\ge\mu n_i$. So the right
side is at most $n-\mu(s_1-1+n_2+\dots+n_k)=n-\mu(n-1)$.
\end{proof}

\begin{lemma}\label{lem:mu}
\textup{(a)} If $p\le1/2$ and $m=\floor{1/p}$, then $g(s)\ge(1-\frac1m)(s-1)$ for all $s\ge2$.

\textup{(b)} If $p\ge1/2$ and $r=\ceil{2/(1-p)}-1$, then $g(s)\ge\frac{s-1}{r-1}$ for all $s\ge2$ with $g(s)\ge1$.
\end{lemma}

\begin{proof}
(a) Since $p\le1/m$, we have $\ceil{ps}\le\ceil{s/m}\le(s+m-1)/m$. So $g(s)\ge s-1-(s-1)/m$.

(b) From $2/(1-p)\ge4$ we get $r\ge3$, and by definition $2/(1-p)\le r+1$. Let $j=g(s)\ge1$. Then $(1-p)s<j+1$, and hence
\[
  s<\frac{j+1}{1-p}\le\frac{(j+1)(r+1)}2=j(r-1)+2-\frac{(j-1)(r-3)}2\le j(r-1)+2 .
\]
So the integer $s-1$ is at most $j(r-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
The two lemmas give the upper bounds, because lazy burning numbers are integers. For $p\le1/2$ we get
$b_{L,p}(H)\le1+\floor{(n-1)/m}=\ceil{n/m}$, and for $p\ge1/2$ we get $b_{L,p}(H)\le n-\ceil{(n-1)/(r-1)}$. It remains to find
hypergraphs with these numbers.

Let $p\le1/2$. Then $m\ge2$, edges with two vertices are flammable, and so such hypergraphs exist for all $n$. We have
$1<p(m+1)\le1+1/m<2$, hence $g(m+1)=m-1\ge1$. Let $k=\floor{(n-1)/m}$. Let $H_0$ have the vertices $1,\dots,km+1$ and the $k$
edges
\[
  \{(i-1)m+1,\ (i-1)m+2,\ \dots,\ im+1\}\qquad(1\le i\le k),
\]
so that consecutive edges have one common vertex. By \eqref{eq:lower}, $b_{L,p}(H_0)\ge km+1-k(m-1)=k+1$. (For $k=0$ this is a
single vertex.) We obtain $H$ by joining each of the other $n-1-km$ vertices to the vertex $1$ with an edge of size $2$. Let $S$
be a set that burns $H$. In $S$ we replace every vertex outside $H_0$ by the vertex $1$. The new set $S'$ is not larger than $S$
and still burns everything. The vertices outside $H_0$ now catch fire only from the vertex $1$, so they do not help to burn
$H_0$. Therefore $S'$ burns $H_0$, and $|S|\ge|S'|\ge k+1=\ceil{n/m}$.

Let $p\ge1/2$. An edge with $s$ vertices is flammable if and only if $s\ge1/(1-p)$. So for $n<1/(1-p)$ there is no hypergraph
as in the theorem, and for $n\ge1/(1-p)$ the hypergraph with the single edge $V(H)$ is one. The definition of $r$ gives
$1\le(1-p)r<2$ and thus $g(r)=1$. If $1/(1-p)\le n\le r$, then $g(n)=1$, and the hypergraph with one edge has
$b_{L,p}(H)\ge n-1$ by \eqref{eq:lower}, as claimed. Let $n>r$, and let $k=\ceil{(n-1)/(r-1)}$. We take the vertices
$1,\dots,n$ and the $k$ edges
\[
  \{(i-1)(r-1)+1,\ \dots,\ (i-1)(r-1)+r\}\quad(1\le i\le k-1)\qquad\text{and}\qquad\{n-r+1,\dots,n\}.
\]
The first $k-1$ edges cover the vertices up to $(k-1)(r-1)+1$. Since $(k-1)(r-1)<n-1\le k(r-1)$, the last edge meets them and
contains the other vertices. So $H$ is connected, and $b_{L,p}(H)\ge n-k$ by \eqref{eq:lower}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:which}]
If $p=1/m$, then the largest value in Theorem~\ref{thm:bound} is $\ceil{n/m}=\ceil{pn}$. If $p<1/2$ is not of this form and
$m=\floor{1/p}$, then $p<1/m$, and $\ceil{n/m}-\ceil{pn}>n(\frac1m-p)-1$ is positive for large $n$. Now let $p>1/2$. Then
$r-1\ge\frac2{1-p}-2=\frac{2p}{1-p}$. So the largest value is more than
\[
  n-1-\frac{(1-p)(n-1)}{2p}=(n-1)\,\frac{3p-1}{2p},\qquad\text{and}\qquad
  \frac{3p-1}{2p}-p=\frac{(2p-1)(1-p)}{2p}>0 .
\]
Hence it is larger than $pn+1$ for large $n$.

Now we look at small $n$. Let $p\le1/2$ and $m=\floor{1/p}$. If $n\le m$, then the largest value is $1$. If $m<n\le2m$, then it
is $2$, and $\ceil{pn}\ge2$ because $p(m+1)>1$. So a counterexample has $n>2m$ vertices. This means $n\ge5$, and $n=5$ only if
$m=2$, that is $1/3<p\le1/2$. In this case the largest value for $n=5$ is $3$, and $\ceil{5p}=2$ exactly for $p\le2/5$. Let
$p>1/2$. Then $r\ge4$. If $n\le r$, then the largest value is $n-1$, and $\ceil{pn}\ge n-1$ because $(1-p)n<2$. If $n=5$ and
$r=4$, then the largest value is $3$, and $\ceil{5p}\ge3$. So there is no counterexample with $p>1/2$ and $n\le5$.
\end{proof}

\section{Equal lazy burning numbers and different burning numbers}

\begin{proof}[Proof of Theorem~\ref{thm:rounds}]
Let $H$ have the edges $\{1,2\}$ and $\{1,2,3,4\}$. For $p=1/4$ one burning vertex is enough in both edges. For $p=1/2$ the
edge $\{1,2\}$ needs one burning vertex and the edge $\{1,2,3,4\}$ needs two. In both cases everything burns in the end if the
vertex $1$ is set on fire, so both lazy burning numbers are $1$. After one round only one vertex burns. For $p=1/4$ we choose
the vertex $1$, and after the second round all vertices burn. Hence $b_{1/4}(H)=2$. For $p=1/2$ the fire can spread in the
second round only through the edge $\{1,2\}$, to one vertex, and one more vertex is chosen. So at most three vertices burn after
two rounds, and $b_{1/2}(H)\ge3$. If we choose $1$ and then $3$, then all vertices burn after three rounds.

Now let $H$ have at most three vertices. If all edges have the same size, then the assertion of Conjecture 3.13 is true by
\cite[Corollary 3.15]{BHHJP}, and it is trivial if there is no edge. Otherwise $H$ has three vertices, the edge $V(H)$, and at
least one edge of size $2$. For $p\le1/2$ the edges of size $2$ need one burning vertex, and $V(H)$ needs at most two. So
$b_{L,p}(H)=1$, and $b_p(H)=2$: we choose a vertex of an edge of size $2$ and then the vertex outside this edge. For
$1/2<p\le2/3$ we have $b_{L,p}(H)=2$, and for $p>2/3$ we have $b_{L,p}(H)=3$. In each of these two cases $b_p(H)$ does not depend
on $p$. So equal lazy burning numbers give equal burning numbers.

For the last statement let $n\ge3$, and let $H_n$ have the vertices $1,\dots,n$, the edges $\{1,2\},\{2,3\},\dots,\{n-1,n\}$, and
the edge $\{1,\dots,n\}$. For $p=1/n$ every edge needs only one burning vertex, so $b_{L,p}(H_n)=1$ and $b_p(H_n)=2$. For $q=1/2$
the edges of size $2$ still need only one, and again $b_{L,q}(H_n)=1$. We show that $b_q(H_n)\ge\sqrt{n/2}$. The vertex that is
chosen in round $i$ can spread the fire along the edges of size $2$ to at most $2(j-i)$ other vertices until the end of round
$j$. So with these edges alone at most $1+3+\dots+(2j-1)=j^2$ vertices burn after $j$ rounds. The large edge needs at least $n/2$
burning vertices. If all vertices burn after $j$ rounds, then either $j^2\ge n$, or the large edge spreads the fire for the first
time in some round $i\le j$. In the second case at least $n/2$ vertices burn after $i-1$ rounds because of the small edges alone, so
$(i-1)^2\ge n/2$. In both cases $2j^2\ge n$.
\end{proof}

The hypergraphs $H_n$ are those of \cite[Proposition 2]{HeA}. There the burning number is determined exactly:
$b_p(H_n)=\min\{\ceil{\sqrt n},\,1+\ceil{\sqrt{\ceil{pn}}}\}$ for all $n\ge3$ and $0<p\le1/2$.

\section{Automorphisms and lazy burning numbers of designs}

In this section the original rule holds: a point catches fire if all other points of a block that contains it are on fire. An
\emph{automorphism} of a design without repeated blocks is a permutation of the points that maps blocks to blocks. A \emph{subsystem} of
a Steiner triple system is a
set $T$ of points that contains with any two of its points also the third point of their block. The points that burn in the end
after a set $S$ was set on fire form the smallest subsystem that contains $S$. We say that $S$ \emph{generates} this subsystem.
So $b_L$ is the least number of points that generate the whole system. A subsystem $T$ that is not the whole system has at most
$(v-1)/2$ points: if $x$ is a point outside $T$, then the $|T|$ blocks through $x$ and a point of $T$ are different, and the third
point of each of them lies outside $T$.

\subsection{The system \texorpdfstring{$H$}{H}}

The points are the integers modulo $31$. Let
\[
  Q=\{1,2,4,5,7,8,9,10,14,16,18,19,20,25,28\}
\]
be the set of the nonzero squares. Since $-1$ is not a square modulo $31$, exactly one of the numbers $y-x$ and $x-y$ lies in $Q$
for any two different points $x,y$. The blocks of $H$ are the sets
\[
  \{x,\ y,\ x+6(y-x)\}\qquad\text{with } y-x\in Q .
\]
Modulo $31$ we have $6^2=5$ and $6^3=-1$. For $z=x+6(y-x)$ we have $z-y=5(y-x)=6^2(y-x)$ and $x-z=-6(y-x)=6^4(y-x)$. These are elements of $Q$, and
$y+6(z-y)=y+6^3(y-x)=x$ and $z+6(x-z)=x+(6-6^2)(y-x)=y$. So we get the same block from the ordered pairs $(x,y)$, $(y,z)$ and
$(z,x)$, and from no other pair. Therefore any two points lie in exactly one block, and $H$ is a Steiner triple system. The
$31\cdot15=465$ maps $x\mapsto\alpha x+\beta$ with $\alpha\in Q$ are automorphisms.

Two points generate only their block, so $b_L(H)\ge3$. The points $0,1,2$ generate the whole system. To see this, look at the
blocks
\begin{gather*}
  \{0,1,6\},\ \{1,2,7\},\ \{0,2,12\},\ \{0,7,11\},\ \{1,12,8\},\ \{2,6,26\},\ \{0,8,17\},\\
  \{0,26,25\},\ \{2,8,3\},\ \{1,11,30\},\ \{6,8,18\},\ \{0,3,16\},\ \{0,30,5\}
\end{gather*}
in this order. The first two points of each block belong to $0,1,2$ or are the last points of earlier blocks. So the three points
generate at least $3+13=16$ points, which is more than $(31-1)/2$. Thus $b_L(H)=3$.

\subsection{The system \texorpdfstring{$G$}{G}}

The points are the $31$ nonzero vectors of $\FF_2^5$. Let $L=\{0,a,b,c\}$ be a subspace with four elements, so $c=a+b$. The other
vectors form seven cosets of $L$ with four elements each. We number them by the nonzero vectors of $\FF_2^5/L\cong\FF_2^3$, written
as binary numbers. So the cosets are $C_1,\dots,C_7$, and $C_i+C_j=C_k$ if and only if $\{i,j,k\}$ is one of the seven lines
\[
  \{1,2,3\},\ \{1,4,5\},\ \{1,6,7\},\ \{2,4,6\},\ \{2,5,7\},\ \{3,4,7\},\ \{3,5,6\}
\]
in Figure~\ref{fig:fano}. For every $i$ we choose a permutation $\sigma_i$ of $\{a,b,c\}$:
\[
  \sigma_1=(a\,b),\qquad\sigma_2=(b\,c),\qquad\sigma_3=(a\,b\,c),\qquad\sigma_4=\sigma_5=\sigma_6=\sigma_7=\id .
\]
The blocks of $G$ are
\begin{enumerate}
\item[(1)] the set $\{a,b,c\}$,
\item[(2)] the sets $\{u,\ x,\ x+\sigma_i(u)\}$ with $u\in\{a,b,c\}$, $x\in C_i$, $1\le i\le7$,
\item[(3)] the sets $\{x,\ y,\ x+y\}$ with $x\in C_i$, $y\in C_j$, $i\ne j$.
\end{enumerate}
If all $\sigma_i$ were the identity, this would be the projective system $\mathrm{PG}(4,2)$ with the blocks $\{x,y,x+y\}$. In any case
two different points lie in exactly one block. For two of the points $a,b,c$ it is the block (1). For $u\in\{a,b,c\}$ and $x\in C_i$ it
is the block $\{u,x,x+\sigma_i(u)\}$. For two points $x,x'$ of $C_i$ it is the block of the kind (2) with $\sigma_i(u)=x+x'$. For two
points in different cosets it is a block of the kind (3). So $G$ is a Steiner triple system.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,v/.style={circle,fill=black,inner sep=1.7pt}]
  \coordinate (p1) at (-2,0);
  \coordinate (p2) at (2,0);
  \coordinate (p3) at (0,0);
  \coordinate (p4) at (0,3.464);
  \coordinate (p5) at (-1,1.732);
  \coordinate (p6) at (1,1.732);
  \coordinate (p7) at (0,1.155);
  \draw (p1)--(p2)--(p4)--cycle;
  \draw (p1)--(p6);
  \draw (p2)--(p5);
  \draw (p4)--(p3);
  \draw (p7) circle (1.155);
  \foreach \i in {1,...,7} {\node[v] at (p\i) {};}
  \node[left] at (p1) {$C_1$, $(a\,b)$};
  \node[right] at (p2) {$C_2$, $(b\,c)$};
  \node[below] at (p3) {$C_3$, $(a\,b\,c)$};
  \node[above] at (p4) {$C_4$, $\id$};
  \node[left] at (-1.1,1.85) {$C_5$, $\id$};
  \node[right] at (1.1,1.85) {$C_6$, $\id$};
  \node[right] at (0.12,1.42) {$C_7$, $\id$};
\end{tikzpicture}
\caption{The seven cosets of $L$ with the permutations $\sigma_i$. The line at the bottom is $\{C_1,C_2,C_3\}$, and the circle is
$\{C_3,C_5,C_6\}$.}
\label{fig:fano}
\end{figure}

\emph{Step 1: any three points $x,y,z$ lie in a subsystem that is not the whole system, and so $b_L(G)\ge4$.} Let $U$ be the
subspace that is spanned by $a,b,x,y,z$. If $U\ne\FF_2^5$, then $U\setminus\{0\}$ is a subsystem. For $U$ is a union of $L$ and some of
the cosets, it is closed under addition, and so it contains with two points of a block also the third. If $U=\FF_2^5$, then $x,y,z$
span a subspace $E$ with eight elements and $E\cap L=\{0\}$. Two different elements of $E$ lie in different cosets of $L$. So the
blocks through two points of $E$ are of the kind (3), and $E\setminus\{0\}$ is a subsystem with seven points.

\emph{Step 2: every automorphism of $G$ maps $\{a,b,c\}$ to itself.} We show that $\{a,b,c\}$ is the only block $B$ with the property that
$B$ and any point $z$ outside $B$ together generate a subsystem with exactly seven points. It has this property: with a point of $C_i$
it generates $\{a,b,c\}\cup C_i$.

Let $B=\{u,x,x+\sigma_i(u)\}$ be a block of the kind (2). None of the points $a,b,c$ has the same image under all seven permutations,
because $\sigma_4=\id$, $\sigma_1$ moves $a$ and $b$, and $\sigma_2$ moves $c$. So there is a $j$ with $\sigma_j(u)\ne\sigma_i(u)$, and
then $j\neq i$. We take a point $y\in C_j$ and add it to $B$.

Let $B=\{x,y,x+y\}$ be a block of the kind (3), with $x\in C_i$, $y\in C_j$, $x+y\in C_k$. The permutations $\sigma_i,\sigma_j,\sigma_k$
are not all equal, because $\{i,j,k\}$ is a line, and every line is either $\{1,2,3\}$ or contains exactly one of the numbers $1,2,3$.
After renaming the three points we have $\sigma_i(u)\ne\sigma_j(u)$ for some $u\in\{a,b,c\}$. We add the point $u$ to $B$.

In both cases the generated subsystem contains the points
\[
  u,\quad x,\quad x+\sigma_i(u),\quad y,\quad y+\sigma_j(u),\quad x+y,\quad x+y+\sigma_i(u),\quad x+y+\sigma_j(u).
\]
For the last two look at the block through $x+\sigma_i(u)$ and $y$ and at the block through $x$ and $y+\sigma_j(u)$. These are eight
different points: one in $L$, two in $C_i$, two in $C_j$, and three in the coset that contains $x+y$. So $B$ does not have the property.

\emph{Step 3: $G$ has at most $256$ automorphisms.} Let $\varphi$ be an automorphism, and let $\alpha$ be the permutation of
$\{a,b,c\}$ that it induces by Step 2. The sets $\{a,b,c\}\cup C_i$ are the subsystems that are generated by $\{a,b,c\}$ and one more
point. So $\varphi$ permutes them, say $\varphi(C_i)=C_{\beta(i)}$. The blocks of the kind (3) are those without a point of
$\{a,b,c\}$, so $\varphi$ maps them to each other. This means
\begin{equation}\label{eq:sum}
  \varphi(x+y)=\varphi(x)+\varphi(y)\qquad\text{if $x$ and $y$ lie in different cosets $C_i$ and $C_j$.}
\end{equation}
Let $x\in C_i$. The block $\{u,x,x+\sigma_i(u)\}$ is mapped to the block through $\alpha(u)$ and $\varphi(x)\in C_{\beta(i)}$, so
$\varphi(x+\sigma_i(u))=\varphi(x)+\sigma_{\beta(i)}(\alpha(u))$. With $v=\sigma_i(u)$ this says
\begin{equation}\label{eq:lambda}
  \varphi(x+v)=\varphi(x)+\lambda_i(v)\quad\text{for } v\in\{a,b,c\},\qquad\text{where }\lambda_i=\sigma_{\beta(i)}\,\alpha\,\sigma_i^{-1}.
\end{equation}
Let $x\in C_i$ and $y\in C_j$ with $i\ne j$, and let $x+y\in C_k$. By \eqref{eq:lambda} and \eqref{eq:sum} the point
$\varphi(x+y+v)$ is equal to $\varphi(x+y)+\lambda_k(v)$ and also to $\varphi(x+v)+\varphi(y)=\varphi(x+y)+\lambda_i(v)$. Hence
$\lambda_i=\lambda_k$. For given $i\ne k$ there is such a $j$. So $\lambda_1,\dots,\lambda_7$ are the same permutation $\lambda$, and
\[
  \sigma_{\beta(i)}=\lambda\,\sigma_i\,\alpha^{-1}\qquad(1\le i\le7).
\]
For $i=4,5,6,7$ the right side is $\lambda\alpha^{-1}$. So $\lambda\alpha^{-1}$ occurs at least four times among
$\sigma_1,\dots,\sigma_7$, and this is true only for the identity. Therefore $\lambda=\alpha$, and conjugation with $\alpha$ maps the set
$\{(a\,b),(b\,c),(a\,b\,c)\}$ to itself. In particular, $\alpha$ commutes with $(a\,b\,c)$, so it is a power of $(a\,b\,c)$. A power
different from the identity permutes $(a\,b),(b\,c),(a\,c)$ cyclically under conjugation and does not map $\{(a\,b),(b\,c)\}$ to itself.
So $\alpha=\lambda=\id$, and $\beta(i)=i$ for $i=1,2,3$.

We choose points $x_1\in C_1$, $x_2\in C_2$ and $x_4\in C_4$. Now \eqref{eq:lambda} says that $\varphi(x+v)=\varphi(x)+v$, and together with
\eqref{eq:sum} it follows that $\varphi$ is determined by $\varphi(x_1)$, $\varphi(x_2)$ and $\varphi(x_4)$. There are at most four
possibilities for $\varphi(x_1)\in C_1$, four for $\varphi(x_2)\in C_2$, and $16$ for $\varphi(x_4)\in C_4\cup\dots\cup C_7$. This gives at most
$4\cdot4\cdot16=256$ automorphisms. This proves the first part of Theorem~\ref{thm:designs}.

All $256$ choices are possible, since the corresponding linear maps are automorphisms. So $256$ is the exact number.

\subsection{What is true, and systems with fewer points}

\begin{proposition}\label{prop:true}
Let $H$ be a BIBD$(v,k,1)$ with $k\ge3$, that is, a Steiner system $S(2,k,v)$, and let $b=b_L(H)$. Then $H$ has at most
$v(v-1)\cdots(v-b+1)$ automorphisms. If $H$ is a Steiner triple system, then it has at most
\[
  \prod_{i=0}^{b-1}(v+1-2^i)
\]
automorphisms. For the projective systems $\mathrm{PG}(b-1,2)$ this is the exact number.
\end{proposition}

\begin{proof}
Let $x_1,\dots,x_b$ be points that burn everything. Suppose that an automorphism $\varphi$ fixes these points. If $\varphi$ fixes all points of a
block but one, then it fixes at least two points of the block. So it maps the block to itself, because $\lambda=1$, and fixes the last
point too. Since the fire reaches all points, $\varphi$ is the identity. Hence an automorphism is determined by the images of
$x_1,\dots,x_b$. These are $b$ different points.

Let $H$ be a Steiner triple system, and let $T_i$ be the subsystem that is generated by $x_1,\dots,x_i$. The point $x_{i+1}$ does not
lie in $T_i$, because otherwise we could leave it out. So $T_i$ is a proper subsystem of $T_{i+1}$, which gives
$|T_{i+1}|\ge2|T_i|+1$ and thus $|T_i|\ge2^i-1$. The image of $x_{i+1}$ lies outside the image of $T_i$. If the images of
$x_1,\dots,x_i$ are given, there are at most $v-(2^i-1)$ possibilities for it. The points of $\mathrm{PG}(b-1,2)$ are the nonzero
vectors of $\FF_2^b$, and the automorphisms are the $\prod_{i=0}^{b-1}(2^b-2^i)$ invertible linear maps.
\end{proof}

So a BIBD$(v,k,1)$ with $A$ automorphisms has $b_L\ge\log A/\log v$: a large automorphism group forces a large lazy burning number, but a
small group says nothing.

\begin{proof}[End of the proof of Theorem~\ref{thm:designs}]
Let $H$ and $G$ be Steiner triple systems with $v<31$ points such that $b_L(H)<b_L(G)$. By a theorem of Doyen \cite{Doyen} and Teirlinck
\cite{Teirlinck}, see \cite[Theorem 3.11]{BDJMP}, the only systems with at most $27$ points and a lazy burning number greater than $3$ are
$\mathrm{PG}(3,2)$ with $15$ points and $\mathrm{AG}(3,3)$ with $27$ points. There are no Steiner triple systems with $28$, $29$ or $30$
points. So $G$ is one of these two systems, and $b_L(H)=3$. By Proposition~\ref{prop:true}, $H$ has at most $v(v-1)(v-3)$ automorphisms,
which is $2520$ for $v=15$ and $16848$ for $v=27$. But $\mathrm{PG}(3,2)$ has $20160$ automorphisms and $\mathrm{AG}(3,3)$ has $303264$.
So $H$ does not have more automorphisms than $G$.
\end{proof}

\subsection{Smaller examples with \texorpdfstring{$\lambda=2$}{lambda = 2}}\label{sec:lambda}

Let $q$ be $13$ or $25$, and let $w$ be an element of the field $\FF_q$ with $w^2=w-1$. For $q=13$ we can take $w=4$. For $q=25$ such an
element exists, because these are the elements of order $6$, and it does not lie in $\FF_5$. The points of the design $H_q$ are the elements of
$\FF_q$, and its blocks are the sets $\{x,y,x+w(y-x)\}$ with $x\ne y$.

\begin{lemma}\label{lem:Hq}
$H_q$ is a BIBD$(q,3,2)$ without repeated blocks, and $b_L(H_q)=2$. $H_{13}$ has at least $156$ automorphisms and $H_{25}$ has at least
$1200$.
\end{lemma}

\begin{proof}
Let $z=x+w(y-x)$. Since $w^3=-1$ and $w-w^2=1$, we get $z-y=w^2(y-x)$, $y+w(z-y)=x$ and $z+w(x-z)=y$. So the block $\{x,y,z\}$ comes from
the ordered pairs $(x,y)$, $(y,z)$, $(z,x)$ and from no others. The points $x$ and $y$ lie in the blocks with the third points
$x+w(y-x)$ and $y+w(x-y)=x+(1-w)(y-x)$. These are different, because $2w=1$ would give $w^2-w+1=3/4\ne0$.

The $q(q-1)$ maps $x\mapsto\alpha x+\beta$ with $\alpha\ne0$ are automorphisms. For $q=25$ the map $x\mapsto x^5$ is one as well: $w^5$ is
the other root $1-w$ of $t^2-t+1$, and so the block of the pair $(x,y)$ is mapped to the block of the pair $(y^5,x^5)$.

Let $C$ be the set that burns in the end if $0$ and $1$ are set on fire. If $x,y\in C$, then $(1-w)x+wy\in C$. For $x=0$ and for $y=0$ we see
that multiplication by $w$ and by $1-w$ maps $C$ to itself. Both maps are injective and $C$ is finite, so $wC=C$ and $(1-w)C=C$. Hence the
sum of any two elements of $C$ lies in $C$. So $C$ is an additive group that contains $1$ and with every element also its product with $w$.
For $q=13$ this gives $C=\FF_{13}$. For $q=25$ we get $C=\FF_{25}$, because $w$ does not lie in $\FF_5$.
\end{proof}

\emph{25 points, no repeated blocks.} On the points of $\mathbb Z_5\times\mathbb Z_5$ consider the $50$ sets
\[
  \{(0,0),(1,0),(0,1),(4,4)\}+t\qquad\text{and}\qquad\{(0,0),(2,0),(0,2),(3,3)\}+t .
\]
The $24$ differences of two elements in the two sets for $t=0$ are the $24$ nonzero elements. So these are the blocks of a
BIBD$(25,4,1)$, which we call $S$. Let $G_{25}$ be the design whose blocks are the $200$ sets of three points that lie in a
common block of $S$. It is a BIBD$(25,3,2)$ without repeated blocks. If two points burn, then the block of $S$ through them burns, and
nothing else. So $b_L(G_{25})\ge3$. An automorphism of $G_{25}$ maps the sets that are burned by two points to such sets, so it is an
automorphism of $S$. By \cite[Table 2]{BHHJP} no BIBD$(25,4,1)$ has more than $504$ automorphisms; there are $18$ of them up to isomorphism
\cite{Spence}. (For $S$ the number is $150$ according to our programs.) The design $H_{25}$ has at least $1200$ automorphisms and
$b_L(H_{25})=2$.

\emph{13 points, with repeated blocks.} Let $D$ be the Steiner triple system on the integers modulo $13$ with the blocks $\{0,1,4\}+i$
and $\{0,2,7\}+i$. It has $39$ automorphisms: there are two Steiner triple systems with $13$ points up to isomorphism, with $6$ and $39$
automorphisms \cite{HO}, and $x\mapsto x+1$ is an automorphism of $D$. If we take every block of $D$ twice, then we get a BIBD$(13,3,2)$
with $b_L\ge3$ for which only $39$ permutations of the points are automorphisms. But $H_{13}$ has at least $156$, and $b_L(H_{13})=2$.

In Table 2 of \cite{BHHJP} automorphisms are counted in another way if blocks are repeated: the exchange of two copies of a block counts as
well. (For the projective plane with seven points and doubled blocks the number there is $21504=168\cdot2^7$.) There is also an example for
this way of counting. Let $D'$ be the system that we get from $D$ if we replace the four blocks
\[
  \{0,1,4\},\ \{0,2,7\},\ \{1,7,9\},\ \{2,4,9\}\qquad\text{by}\qquad\{0,1,7\},\ \{0,2,4\},\ \{1,4,9\},\ \{2,7,9\}.
\]
They cover the same twelve pairs. The blocks of $D$ and of $D'$ together form a BIBD$(13,3,2)$ in which $22$ blocks occur twice, so it has
at least $2^{22}$ automorphisms. Its lazy burning number is $2$: if $0$ and $1$ burn, then so do $4$ and $7$, then $2$ and $9$, and then
$10$ because of the block $\{0,9,10\}$ of $D$. These are seven points, and a subsystem of $D$ that is not the whole system has at most six.
Compare this with the design of the $52$ sets of three points on a common line of the projective plane $\mathrm{PG}(2,3)$, which has $13$
points and $13$ lines with four points. As above, its lazy burning number is at least $3$, and its automorphisms are those of the plane. There
are $5616$ of them.

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They use exact arithmetic and need no other packages. The proofs do not need them.

The program \file{verify.py} starts from the rules of the process. For all $p$ and all $n\le6$ it finds the largest lazy burning number by trying
all hypergraphs that matter. It checks the hypergraphs in the proof of Theorem~\ref{thm:bound} for $n\le11$, Table~\ref{tab:values} and the
examples for Theorem~\ref{thm:rounds}, builds the designs of Section 4 from their descriptions, and computes their lazy burning numbers and
the orders of the automorphism groups that are used. It also shows that $H$ has exactly $465$ automorphisms and that $b_L(G)=4$.

The program \file{second\_check.py} shares no code with the first one. It searches through the sets in which the fire has stopped. It tests
Theorem~\ref{thm:bound} on all hypergraphs with at most four vertices, on $4000$ random ones with five to nine vertices, and on hypergraphs
whose edges all have one common vertex, and it tests Lemma~\ref{lem:mu} for all $p$ with denominator at most $40$. It reads the blocks of
the designs from the file \file{designs.json}, finds the orders of the groups from orbits of stabilizers, and checks the steps of the proof
for $G$ one by one.

\section{Open questions}

1. How large can the burning number $b_p(H)$ be for a connected hypergraph $H$ with $n$ vertices and without non-flammable edges? It is
larger than $b_{L,p}(H)$ \cite[Theorem 2.15]{BHHJP}, so Theorem~\ref{thm:bound} gives a lower bound for the largest value. If $p\le1/2$ and all
edges have two vertices, then $H$ is a graph and $b_p(H)$ is its burning number. For graphs the Burning Number Conjecture of Bonato, Janssen and
Roshanbin \cite{BJR} says that the largest value is $\ceil{\sqrt n}$.

2. Does a BIBD with the largest automorphism group among all BIBDs with the same parameters also have the largest lazy burning number among
them? For Steiner triple systems with $2^b-1$ points this is true. Their lazy burning number is at most $b$ \cite[Theorem 3.15]{BDJMP}. The
projective system $\mathrm{PG}(b-1,2)$ has the lazy burning number $b$, and by Proposition~\ref{prop:true} every system with a smaller lazy
burning number has fewer automorphisms.

3. What is the smallest number of points of two BIBDs without repeated blocks that contradict Conjecture 5.1? By Section~\ref{sec:lambda} it is
at most $25$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for
the contents.

\end{document}